\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=teal]{hyperref}
\hypersetup{pdftitle={Escape and limiting speed in systems of aging springs},pdfauthor={Christopher D. Long}}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,d}
\newcommand{\tr}{\operatorname{tr}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\title{Escape and limiting speed in systems of aging springs}
\author{Christopher D. Long}
\date{25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For continuous symmetric positive stiffness, finiteness of the first moment characterizes escape with nonzero terminal velocity for every sufficiently late launch from the origin. We count returns with multiplicity, compute their divergence at a multiple threshold and distinguish coordinate crossings from returns. Under a no-return hypothesis, we characterize the limiting speed and the rank of its Gram form by a finite-energy criterion. Three decreasing planar stiffness laws with identical instantaneous eigenvalues admit respectively a nonzero terminal velocity, perpetual turning at asymptotically positive speed, and decay of every velocity. These results address questions of Krisner and Troy.
\end{abstract}
\par\normalsize
\renewcommand{\thesection}{A.\arabic{section}}
\renewcommand{\theHsection}{A.\arabic{section}}
\renewcommand{\thethm}{A.\arabic{thm}}
\renewcommand{\theHthm}{A.\arabic{thm}}
\begin{center}\Large\bfseries A. Escape and returns\end{center}
\section{Which conclusions carry over?}
Krisner and Troy \cite[p.~340]{KT} ask about more general stiffness laws (Q1) and systems (Q2) following their Theorems 1.3--1.5. We use continuous stiffness and unit mass, or equivalently constant positive definite mass after a fixed change of coordinates. The norm in the latter case is the mass norm. Theorems~\ref{threshold} and \ref{return} below allow arbitrarily strong coupling and changing eigenspaces. Only the comparison of successive oscillations requires monotone decay. The final section of Part A treats their separate prediction about two stretched exponents.

Let $K:[0,\infty)\to\R^{n\times n}$ be continuous, symmetric and positive definite. Write
\[
 x''+K(t)x=0,\qquad Y_s(s)=0,\quad Y_s'(s)=I
\]
where $Y_s$ is the matrix solution. A return from $s$ at $t>s$ means that some nonzero launch $x=Y_s v$ hits the origin at $t$. Its multiplicity is $\dim\ker Y_s(t)$. Different return times can correspond to different launches. A full terminal family is a matrix solution $B(t)\to I$.

\begin{thm}[Sharp escape criterion]\label{threshold}
The following are equivalent.
\begin{enumerate}
\item $\int_0^\infty t\,\tr K(t)\dd t<\infty$.
\item There is a full terminal family.
\item At some $s\ge0$ every nonzero launch from the origin has a finite nonzero limiting velocity.
\item For all sufficiently late $s$ every nonzero launch has strictly increasing distance from the origin on $(s,\infty)$ and finite nonzero limiting velocity.
\end{enumerate}
Under these conditions $B$ is unique, the bounded solutions are precisely $Bv$, and
\[
 Y_s'(t)\longrightarrow B(s)^t,\qquad Y_s(t)/t\longrightarrow B(s)^t .
\]
Here the superscript $t$ on a matrix denotes transpose. Define
\[
 \mu_1(s)=\sup_{x(s)=0}
 \frac{\int_s^\infty x^t K x\dd t}{\int_s^\infty |x'|^2\dd t}
\]
over locally absolutely continuous paths with finite nonzero denominator. The launch property in item 4 at a specified $s$ holds exactly when $\mu_1(s)<1$. If $\mu_1(0)\ge1$, the unique point $\tau$ with $\mu_1(\tau)=1$ is the largest zero of $\det B$. The property holds precisely for $s>\tau$. Otherwise it holds from $s=0$ inclusive.
\end{thm}

\begin{proof}
Assume the moment condition. The Volterra equation
\[
 B(t)=I-\int_t^\infty (u-t)K(u)B(u)\dd u
\]
has a bounded solution by iteration with majorant $(\int_t^\infty u\|K(u)\|\dd u)^j/j!$ at order $j$. It satisfies $B'=o(1/t)$. Every solution grows at most linearly by the forward integral equation divided by $1+t$ and Gronwall. Thus $x'$ has a finite limit $v_\infty$ since $Kx$ is integrable. The matrix Wronskian gives
\[
 B^t x'-B'^t x=v_\infty,\qquad B^t B'-B'^t B=0 .
\]
At a late time $B$ is invertible, so this velocity map is onto. Its kernel has dimension $n$ and contains the columns of $B$. This proves the boundedness and uniqueness statements and the formula for launches. Invertibility at late times implies item 3.

Conversely if $B\to I$ then $f=\tr B$ has $-f''=\tr(KB)\ge\tr K/2$ eventually since the symmetric part of $B$ is then at least $I/2$. A concave function with finite limit on a tail has decreasing derivative tending to zero. Integrating twice gives the finite first moment. If instead item 3 holds, let $V=Y_s'(\infty)$, which is invertible by testing every initial velocity. Then $Y_s V^{-1}/t\to I$ and $-\tr(Y_s V^{-1})''\ge t\,\tr K/2$ eventually. Integrate once and use convergence of the derivative. Thus either condition implies item 1. Item 4 implies item 3.

For the variational assertions put $A_s f(t)=K(t)^{1/2}\int_s^t f(u)\dd u$ on $t\ge s$, extended by zero on the left. On the common space $L^2([0,\infty),\R^n)$,
\[
 \mu_1(s)=\|A_s\|^2\le\|A_s\|_{\rm HS}^2
 =\int_s^\infty(t-s)\tr K(t)\dd t.
\]
The kernel is continuous in $s$ in Hilbert--Schmidt norm by dominated convergence. Denote the positive eigenvalues of $A_s^*A_s$ in decreasing order by $\mu_j(s)$, with repetitions. They are continuous, tend to zero at infinity, and decrease strictly with $s$. Indeed the path spaces are nested by zero extension. If a $j$th value were unchanged, in the first $j$ eigenspace directions on the smaller space choose a nonzero combination orthogonal in derivative norm to the first $j-1$ directions on the larger space. Equality forces an eigenfunction on the larger space. The weak equation $-x''=\mu_j^{-1}Kx$ then contradicts vanishing on an interval. There are infinitely many positive eigenvalues since the map is injective on functions supported to the right of $s$.

At eigenvalue one the path equation is exactly the spring equation. A square-integrable derivative forces the limiting velocity to vanish. Conversely a bounded column combination vanishing at $s$ has square-integrable derivative and satisfies the weak equation by integration by parts, since a test path grows at most as $\sqrt{t-s}$. Thus
\begin{equation}\label{kernel}
 \#\{j:\mu_j(s)=1\}=\dim\ker B(s).
\end{equation}
If $\mu_1(s)<1$, extend the launch as a constant after any fixed $t>s$ and apply the inequality to this path. Integrating the differential equation yields
\[
 x(t)^t x'(t)=\int_s^t (|x'|^2-x^t Kx)\dd u
 \ \ge (1-\mu_1(s))\int_s^t |x'|^2\dd u>0.
\]
The velocity is nonzero by \eqref{kernel}. At equality $\mu_1(s)=1$ there is a nontrivial bounded launch. For $\mu_1(s)>1$ there is a return by Proposition~\ref{count}, whose proof uses only the spectral facts already proved.
\end{proof}

\begin{prop}[Counting returns]\label{count}
Under the moment condition,
\[
 \sum_{t>s}\dim\ker Y_s(t)
 =\#\{j:\mu_j(s)>1\}
 =\sum_{u>s}\dim\ker B(u)
 \ \le\int_s^\infty(t-s)\tr K(t)\dd t.
\]
\end{prop}
\begin{proof}
For the first equality use the same variational quotient on $[s,t]$ with both endpoint values zero. Its $j$th eigenvalue increases strictly with $t$ by zero extension and the same min--max orthogonality argument. It is continuous by rescaling to a unit interval and starts at zero in the limit $t\downarrow s$. As $t\to\infty$ it increases to $\mu_j(s)$ by density and min--max. Indeed a path may first be truncated to a constant after a large time, then tapered to zero over an arbitrarily long interval at arbitrarily small extra derivative cost. Apply this to a basis of each fixed finite-dimensional testing space. Crossing one is equivalent to a Dirichlet solution, with the stated multiplicity. The second equality follows from \eqref{kernel} and strict decrease. The final bound is the trace bound for $A_s^*A_s$.
\end{proof}

\paragraph{Scalar consequence for Q1.}
For continuous $k>0$, the first moment is necessary and sufficient for a solution with prescribed nonzero finite limit, and equivalently for uniform late escape with nonzero limiting slope. After a late zero the sign of $x'$ is fixed and $x''$ has the opposite sign. Strict decrease of $k$ gives the oscillatory comparisons below without any dilation ansatz. Under the moment condition all nonzero solutions have only finitely many zeros, by bounded or linear asymptotics and uniqueness on compact intervals. For instance $k=(1+t)^{-p}$ has the full terminal property exactly for $p>2$. Finite zero count alone is weaker, as the nonoscillatory Euler equation with $k=c/(1+t)^2$, $0<c\le1/4$, shows.

\section{How returns disappear}
\begin{thm}[Multiple last return]\label{return}
Suppose the moment condition holds and the threshold $\tau$ is positive. Let $E=\ker B(\tau)$ have dimension $r$, and let $\sigma_1,\ldots,\sigma_r$ be the singular values of $D=B'(\tau)|_E$. They are positive. For $s=\tau-h$, $h\downarrow0$, there are exactly $r$ return times counted with multiplicity. As multisets,
\[
 \{h(t_j-\tau):1\le j\le r\}\ \longrightarrow\
 \{\sigma_j^{-2}:1\le j\le r\}.
\]
This uses only a first moment, without an asymptotic intercept.
\end{thm}
\begin{proof}
By uniqueness $D$ is injective and by the Wronskian it maps onto $U=\ker B(\tau)^t$. Put $J=D^{-1}\Pi_U$ with $\Pi_U$ the orthogonal projection. In the decompositions $E\oplus E^\perp$ and $U\oplus U^\perp$, $B(\tau)$ has an invertible lower right block and all other blocks zero. The upper left block of $B(\tau-h)$ is $-hD+O(h^2)$ and the off-diagonal blocks are $O(h)$. The Schur complement yields
\[
 B(s)^{-1}=-J/h+O(1).
\]
Proposition~\ref{count} and continuity of the eigenvalues give exactly $r$ returns for small $h$ (the next eigenvalue at $\tau$ is strictly below one).

Fix $t_0>\tau$. For $t\ge t_0$ reduction of order using the Wronskian gives
\[
 Y_s(t)=B(t)[C(s)+Q(t)B(s)^t],\quad
 C(s)=B(t_0)^{-1}Y_s(t_0),\qquad
 Q(t)=\int_{t_0}^t B^{-1}B^{-t}\dd u .
\]
Here $B^{-t}=(B^{-1})^t$. We have $Q'>0$ in the definite order and $Q(t)/t\to I$. Since $Y_s^tY_s'$ is symmetric, so is $S(s)=-C(s)B(s)^{-t}$. For $v\in U$, the solution $Y_\tau v$ equals $B Jv$ by its data at $\tau$. Thus $C(\tau)|_U=J|_U$. Continuous differentiability of the launch matrix in $s$ (or the fundamental matrix at $s$) gives
\[
 S(s)=JJ^t/h+O(1).
\]
The return equation is singularity of $Q(t)-S(s)$. On every compact positive interval of $u$, the symmetric matrix $h[Q(\tau+u/h)-S(s)]$ converges uniformly to $uI-JJ^t$. Its ordered eigenvalues are strictly increasing in $u$. Bracket each distinct positive eigenvalue of $JJ^t$ by disjoint small intervals. The change of negative index across each such interval gives its full multiplicity of crossings for small $h$. These account for all $r$ returns. The positive eigenvalues of $JJ^t$ are exactly the stated inverse squares.
\end{proof}

\section{What to count during oscillation}
Suppose now $K(t_1)-K(t_2)>0$ in the positive definite order whenever $t_1<t_2$. A zero means $x=0$ and a rest means $x'=0$, each as a vector. For any nonzero trajectory the functions
\[
 |x|^2+x'^t K^{-1}x',\qquad |x'|^2+x^t Kx
\]
are nondecreasing and nonincreasing respectively. Indeed their Stieltjes differentials are $x'^t(\dd K^{-1})x'$ and $x^t(\dd K)x$. The matrices have locally bounded variation by polarization. Under the stronger assumption $K\in C^1$ and $-K'>0$, strictness follows since vector zeros and rests are isolated. In the scalar case strict monotonicity alone suffices by the same isolation and positive mass on each open interval. Thus displacement amplitudes at rests increase and speeds at zeros decrease, strictly under these conditions. A radial extremum need not be a vector rest.

\begin{prop}[Mixed boundary intervals]
On adjacent intervals $[a,b]$, $[b,c]$ prescribe alternating zero and rest boundary conditions, with the same condition at $b$. Suppose the $j$th variational eigenvalue of each mixed problem is one, using the quotient in Theorem~\ref{threshold} restricted to the interval and imposing only the zero endpoint in the path space. Then $c-b>b-a$. This includes the sequence of first mixed events, whenever they occur. In dimension one it gives all the strict consecutive zero-to-extremum and extremum-to-zero inequalities of Krisner and Troy.
\end{prop}
\begin{proof}
At matched lengths $l=b-a$, reflect the left interval about $b$. The two problems have identical path spaces in distance $u$ from $b$, and $K(b-u)>K(b+u)$ for $0<u<l$. The left $j$th eigenvalue is strictly larger by testing on the first $j$ right eigendirections and using compactness of their unit sphere. Each eigenvalue on the right increases strictly with length. At a moving zero end extend paths by zero and use the uniqueness argument of Theorem~\ref{threshold}. At a moving free end extend by a constant. The quotient cannot decrease. In the equality case the orthogonality argument forces an extended eigenfunction constant on the added interval, necessarily zero there since $K$ is invertible. This too contradicts uniqueness. The right interval must therefore be longer. The free end has derivative zero by natural boundary conditions. On short intervals the largest quotient tends to zero. Thus the first event has index one, and in one dimension uniqueness makes successive mixed intervals of a single solution first events.
\end{proof}
No identification of different indices, or of consecutive vector events on a single general trajectory with the first mixed events, is implicit.

\section{A coordinate obstruction}
For a fixed unit vector $e$ consider the following test on a tail. For every solution, every simple zero there of $e^t x$ must be followed forever by a derivative of the same strict sign as at the zero. Under the moment hypothesis this test holds on some tail if and only if $e$ is an eigenvector of $K(t)$ throughout some tail. Sufficiency follows from scalar decoupling and Theorem~\ref{threshold}. For necessity fix a time $s$ on the proposed tail. If $e^t K(s)y>0$ for some $y\perp e$, launch with $x(s)=y$ and $x'(s)=\delta e$. At $\delta=0$ the projected derivative becomes negative immediately. By continuous dependence it is negative at a fixed nearby later time for all sufficiently small positive $\delta$, which contradicts the test. Changing the sign of $y$ proves the claim. A common tail for every projected direction therefore requires $K$ proportional to $I$ there. Even if the onset may depend on direction, it suffices to test a finite basis and its pairwise sums and take the latest onset.

In fact, set
\[
 K(t)=e^{-t}\left[I+\eta
 \begin{pmatrix}\cos t&\sin t\\ \sin t&-\cos t\end{pmatrix}\right],
 \qquad 0<\eta<1/\sqrt2 .
\]
These matrices need not commute. They are positive definite and $-K'>0$ since the oscillatory matrix and its derivative square to $I$ and anticommute. The bounded solution $x=B e_1$ has
\[
 x_2(t)=-\eta e^{-t}\int_0^\infty u e^{-u}\sin(t+u)\dd u+O(e^{-2t})
       =-\tfrac{\eta}{2}e^{-t}\cos t+O(e^{-2t}).
\]
The error follows by one Volterra substitution since $B-I=O(e^{-t})$. The error has the same bound after one derivative by the differentiated integral. Thus this coordinate has infinitely many late simple zeros, while $x$ tends to a nonzero vector. In particular no coordinatewise version of all three scalar conclusions holds in general.

\section{The separate prediction about exponents}
For $k=e^{-\epsilon t^p}$ fix $0<p_-<1<p_+$, take common data $(1,0)$ as in \cite[p.~340]{KT} and let $\epsilon\downarrow0$. The same statements hold for separate fixed nonzero data. Put $m=1/p$, $\lambda=(2/\epsilon)^m$. By \cite[Sections 3--5]{base}, the positive zero count is asymptotic to $\Gamma(1+m)\lambda/\pi$ and the sharp threshold is asymptotic to $\lambda(\log\lambda)^m$. Both ratios (minus exponent over plus exponent) diverge. For bounded solutions the last zero is that threshold.

For the last zeros of the fixed-data solutions put $R=t_{*,+}/t_{*,-}$. By \cite[Theorems A.1 and A.2, Section A.7]{comp},
\[
 \liminf R=0,\qquad \limsup R=\infty .
\]
Even requiring \emph{both solutions unbounded} does not rescue a pointwise order. For each fixed $b>0$ the event $R>b$ has positive relative measure tending to zero on $[E,2E]$ for all sufficiently small $E$. Its complement has asymptotically full relative measure. Removing the discrete resonances of either spring changes neither measure. Taking successively $b=j$ and $b=1/j$ gives both sequences with both solutions unbounded. Hence the predicted ordering holds for counts, for sharp thresholds and in probability under this sampling of the physical parameter. It fails as an eventual statement about the final crossing of each unbounded trajectory.

\paragraph{A stronger sampling statement.}
For almost every fixed $u\in[1,2]$ one has $R(2^{-j}u)\to0$. Indeed for each positive rational threshold the probabilities from \cite[Section A.7]{comp} are summable in $j$ because $m_--m_+>0$. Apply the first Borel--Cantelli lemma and intersect the countably many full-measure sets. The same argument works for any predetermined sequence of scales for which those probabilities are summable. No independence is required.

\paragraph{Precedents and scope.}
For the general theory of principal solutions at infinity see \cite{SH}. Zero-energy matrix solutions and bounded data are classical \cite[Propositions 5.6--5.7]{AKW}. The variational count uses standard matrix oscillation and Birman--Schwinger ideas \cite{SU,Weder}. The present note gives direct proofs for the aging-spring questions, including the moving launch time and the coordinate obstruction. It assumes symmetric positive stiffness and no damping or forcing. We make no claim of priority for matrix oscillation theory, the scalar comparison principle or the existence of a normalized matrix at infinity.
\clearpage
\setcounter{section}{0}
\renewcommand{\thesection}{B.\arabic{section}}
\renewcommand{\theHsection}{B.\arabic{section}}
\renewcommand{\thetheorem}{B.\arabic{theorem}}
\renewcommand{\theHtheorem}{B.\arabic{theorem}}
\begin{center}\Large\bfseries B. Speed and direction\end{center}
\noindent Notation is local to each part.
\section{No returns and limiting speed}
Consider $x''+K(t)x=0$ on $[s,\infty)$, $s>0$, with continuous real symmetric $K\ge0$ of size $n$. A launch at $a$ has $x(a)=0$ and $x'(a)\ne0$. A return is a subsequent full vector zero. Suppose there are no returns from $s$. No moment bound, monotonicity or common eigenbasis is assumed. Write $\lambda_1\le\cdots\le\lambda_n$ for the eigenvalues of $K$.

\begin{theorem}
For every solution,
\[
 x'(t)-x(t)/t\longrightarrow0,\qquad
 |x'(t)|\longrightarrow\ell(x)<\infty,\qquad
 \int_s^\infty x(t)^T K(t)x(t)\,\frac{dt}{t}<\infty .
\]
The form $G(x,y)=\lim_{t\to\infty} x'(t)^T y'(t)$ on the solution space is positive semidefinite of rank $d\le n$. One has
\[
 \int_s^\infty t\sum_{i=1}^d\lambda_i(t)\dd t<\infty,\qquad
 d=n\quad\Longleftrightarrow\quad
 \int_s^\infty t\,\tr K(t)\dd t<\infty .
\]
In particular divergence of the first moment of the smallest eigenvalue forces every velocity to tend to zero. For $K>0$ every launch at or after $s$ has strictly increasing distance from the origin.
\end{theorem}

\begin{proof}
Let $Y_a(a)=0$, $Y_a'(a)=I$ denote the launch matrix. For $a=s$, $Y_a$ is invertible for $t>a$. The Wronskian makes $P=Y_a'Y_a^{-1}$ symmetric, and $P'=-K-P^2$. Thus for test paths $z$ supported in $(s,\infty)$,
\[
 \int (|z'|^2-z^TKz)\dd t=\int |z'-Pz|^2\dd t.
\]
The same identity on $[a,b]$ for paths vanishing at both ends, $a>s$, excludes a nonzero solution with two zeros there by uniqueness for $z'=Pz$. Thus $Y_a$ is invertible after every $a\ge s$, and we now use $P$ for its logarithmic derivative.
\newpage
For each constant unit vector $v$, $p=v^TPv$ satisfies $p'\le-p^2$. A negative value would force blowup in finite forward time. Integrating from near $a$ gives $0\le P\le I/(t-a)$. If $K>0$, the derivative of $p$ is strictly negative, so $P>0$ and $x^T x'=x^TPx>0$ for each launch.

Set $r=t-a$, $w=\log r$, $F=x/r$ for a launch at $a$, and $A=I-rP$. With a dot denoting $d/dw$,
\[
 0\le A\le I,\qquad \dot F=-AF,\qquad
 \dot A=A^2-A+r^2 K .
\]
Consequently $F$ is bounded on a tail, and $g=F^TAF=-\tfrac12(|F|^2)_{w}$ is nonnegative and integrable there. Also
\[
 \dot g=-g-|AF|^2+r^2 F^TKF\ge-2g .
\]
Hence $g\to0$, since $g(w+h)\ge e^{-2h}g(w)$ for $0\le h\le1$. It follows that $\dot F\to0$ and $\int|\dot F|^2\dd w<\infty$ by $|AF|^2\le g$.

For $u=\log t$, $f=x/t$, these facts give $f$ bounded, $f_u=x'-x/t\to0$ and $\int^\infty |f_u|^2\dd u<\infty$, since $f_u=\dot F+(a/t)F$ and $du\le dw$. They hold for arbitrary solutions by linearity and the sum of the two launch spaces at $s$ and $s+1$. Those spaces have dimension $n$ each and trivial intersection. With $H=t^2 K$ we have
\[
 f_{uu}+f_u+Hf=0,\qquad
 (f^Tf_u+|f|^2/2)_u=|f_u|^2-f^THf .
\]
The expression differentiated is bounded and the positive term on the right is integrable. Thus $\int^\infty f^THf\dd u<\infty$ and the expression has a limit. Since $f_u\to0$, both $|f|$ and $|x'|$ have the same limit. Polarization gives $G$, a limit of Gram matrices of rank at most $n$.

Choose $d$ solutions orthonormal for $G$ and collect their $f$ columns in $M$. Then $M^TM\to I_d$, so $MM^T$ dominates half the orthogonal projection onto its range eventually. By the minimum trace principle,
\[
 \tfrac12 t^2\sum_{i=1}^d\lambda_i(t)\le \tr(M^T H M).
\]
Integration proves the bound. Conversely, with finite first moment, take $a$ so late that $m=\int_a^\infty (t-a)\|K(t)\|\dd t<1/2$. The launch integral equation gives $\sup_{a<t\le T}\|Y_a(t)\|/(t-a)\le 1/(1-m)$ for every $T$. Thus $Y_a'$ converges to a matrix within $m/(1-m)<1$ of $I$. This proves full rank.
\end{proof}

\paragraph{Testing the hypothesis.}
No return from $s$ is equivalent to nonnegativity of $\int(|z'|^2-z^TKz)$ for compactly supported piecewise smooth paths with $z(s)=0$. Necessity follows by the square identity and approximation in $H^1$ on a finite interval. Conversely extend a returning solution by zero. Its form vanishes, so by polarization it pairs to zero with every test path. Integration by parts forces zero derivative at the return, a contradiction.
\clearpage
\section{The same two eigenvalues give three outcomes}

\begin{theorem}
On a common tail there are three real analytic planar stiffness laws with exactly the same eigenvalues at every time, $K>0$, $-K'>0$ and $\|K(t)\|=o(t^{-2})$. All are free of returns. For each launch time on the tail the following hold.
\begin{enumerate}
\item For the first law some launch has a nonzero limiting velocity.
\item For the second some launch has positive limiting speed and every unit vector is a limit point of its velocity direction. Every nonzero scalar projection of this launch changes sign infinitely often.
\item For the third every solution has velocity tending to zero.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $u=\log t$, $q=1/u$, $L=\log u$, and let $R(\theta)$ be planar rotation by $\theta$. Work for sufficiently large $u$. Begin with the second law. Specify the exact solution
\[
 f_*(u)=e^{2/L}R(\theta)e_1,\qquad
 \theta=\log L,\qquad x_*(t)=t f_*(\log t).
\]
Put $a=2q/L^2$, $b=q/L$, so the logarithmic amplitude derivative is $-a$ and $\theta_u=b$. Set
\[
 C=\begin{pmatrix}
 a+a_u-a^2+b^2 & -b-b_u+2ab\\
 -b-b_u+2ab & q
 \end{pmatrix},\qquad
 K_2=t^{-2}R(\theta) C R(\theta)^T .
\]
The first column of $C$ is exactly $-e^{-2/L}R(\theta)^T(f_{*,uu}+f_{*,u})$, proving the equation. With $D=\mathrm{diag}(1/L,1)$ we have
\[
 q^{-1}D^{-1}CD^{-1}\to
 \begin{pmatrix}2&-1\\-1&1\end{pmatrix}=C_0>0,\qquad
 q^{-1}D^{-1}C_uD^{-1}\to0 .
\]
Indeed each derivative of $q^i L^{-j}$ equals $-(i+j/L)q^{i+1}L^{-j}$. Write $\alpha<\beta$ for the eigenvalues of $C$. The trace and determinant give $\beta\sim q$, $\alpha\sim q/L^2$.

For $J=R'(0)$ the derivative $-t^3 K_2'$ in the rotating basis is
$2C-C_u-b[J,C]$, where $[J,C]=JC-CJ$. The entries of $[J,C]$ are $O(q)$, hence after the same scaling the commutator term is $O(bL^2)=o(1)$. The limit is $2C_0>0$, proving strict decrease. Differentiating the simple eigenvalues against unit eigenvectors therefore gives $2\alpha-\alpha_u>0$ and $2\beta-\beta_u>0$. In fact $|\alpha_u|,|\beta_u|=O(q^2)$ from $\|C_u\|=O(q^2)$.

Use the two other laws
\[
 K_1=t^{-2}\mathrm{diag}(\alpha,\beta),\qquad
 K_3=t^{-2}R(\psi)\mathrm{diag}(\alpha,\beta)R(\psi)^T,
 \qquad \psi_u=L^{-2}.
\]
For the third, $-t^3 K_3'$ in its moving frame has diagonal entries asymptotic to $2\alpha,2\beta$ and off-diagonal magnitude $O(q/L^2)=o(\sqrt{\alpha\beta})$. Thus all three have the required strict signs and spectra. Since $\beta\to0$, take the tail so that $K_i\le I/(8t^2)$. For a path vanishing at both endpoints integration by parts gives $\int |z|^2/t^2\le 2\int |z||z'|/t\le 2\|z/t\|_2\|z'\|_2$. The resulting strict form bound excludes returns.

\medskip
For $K_1$, $\int^\infty\alpha\dd u<\infty$. A first-axis launch has nonzero limiting velocity by the late launch estimate in Theorem B.1, after increasing the common starting time if necessary.

For $K_2$ the explicit solution has speed tending to one and $x_*'=R(\theta)e_1+o(1)$. Since $\int^\infty\beta\dd u=\infty$, Theorem B.1 gives rank exactly one. Thus every solution satisfies
\[
 x'=c R(\theta)e_1+o(1),\qquad x/t=c R(\theta)e_1+o(1),
 \qquad c=G(x,x_*).
\]
Indeed $G(x-cx_*,x-cx_*)=0$. To see that some launch has $c\ne0$ at \emph{each} prescribed time $a_0$ on the tail, minimize the quadratic energy
\[
 \int_{a_0}^\infty (|y'|^2-y^T K_2 y)\dd t
 \quad\text{subject to}\quad y(a_0)=x_*(a_0),\quad y'\in L^2 .
\]
Write $y=x_*(a_0)+z$. On zero-trace paths the derivative norm is complete by identification with $L^2$ via integration. The preceding Hardy estimate holds there by truncation on finite intervals (the upper boundary term is nonpositive). The quadratic part dominates half the squared norm and the linear part is bounded by Cauchy--Schwarz since $K_2$ is integrable. The unique minimizer exists by the Hilbert space representation theorem and solves the equation by compact variations. Now $y=O(\sqrt t)$, so $y'=o(1)$ by Theorem B.1. Thus $x_*-y$ is the desired launch. Since $\theta$ increases without bound, all directions recur in the limit and every fixed nonzero projection takes both signs arbitrarily late.

Finally let $v=R(\psi)e_2$. For any solution of the third system, Theorem B.1 gives
\[
 \int^\infty q|v^Tf|^2\dd u<\infty,\qquad
 \int^\infty |f_u|^2\dd u<\infty .
\]
The periodic matrix $R(\zeta)e_2e_2^T R(\zeta)^T-I/2$ has mean zero and a bounded periodic primitive $P(\zeta)$. Thus
\[
 q(vv^T-I/2)=q L^2\,\frac{d}{du}P(\psi(u)).
\]
The weight $q L^2$ is bounded, eventually decreasing and square integrable. Integrating between fixed $U$ and variable $V$ against $f$ on both sides gives
\[
 \int_U^V q|v^Tf|^2\dd u=\tfrac12\int_U^V q|f|^2\dd u+O(1).
\]
Indeed the two terms involving $f_u$ are bounded by Cauchy--Schwarz, the differentiated weight is integrable, and $f$ is bounded. Since $\int^\infty q=\infty$ and $|f|$ has a limit, that limit must be zero.
\end{proof}

\clearpage
\section{An exact criterion from the stiffness alone}
Use $u=\log t$, $H=t^2K(t)$ as above. A path $w$ on a tail is admissible if it is locally absolutely continuous and
\begin{equation}\label{B-action}
 w_u=H^{1/2}h,\qquad
 E(w)=\int^\infty (|H^{1/2}w|^2+|h|^2)\dd u<\infty
\end{equation}
for some measurable control $h$. Take the least norm control when needed. In a principal direction with eigenvalue $b>0$ the two costs weight the squared position by $b$ and the squared component of the ambient derivative by $1/b$. A zero eigenvalue forbids that component of the derivative. Differentiating in rotating coordinates without their rotation term would change the test.

\begin{theorem}[Geometric rank and asymptotic equivalence]\label{B-rank}
Under the assumptions of Theorem B.1 the following four spaces of vector paths have exactly the same classes modulo paths tending to zero:
\begin{enumerate}
\item velocities $v(u)=x'(e^u)$,
\item admissible paths,
\item solutions of $y_u=-H y$,
\item solutions of $y_u=-\bar H y$, where $\bar H$ replaces $H$ by its average on each successive unit interval in $u$.
\end{enumerate}
The common quotient has inner product $\lim w_1^T w_2$ and dimension $d$. In particular $d$ is the largest number of admissible columns forming a matrix $W$ with $W^TW\to I$. Every velocity converges as a vector if and only if a maximal such frame converges. The correspondence is at infinity and need not use the same initial values.
\end{theorem}

\begin{proof}
Products of admissible paths have integrable derivative by Cauchy--Schwarz. In particular their norms have limits, and the quotient is an inner product space of dimension at most $n$ by finite Gram matrices. First observe that
\[
 \sup_{j\ \mathrm{large}}\int_j^{j+1}\|H\|\dd u\le C_n.
\]
Indeed test the nonnegative form with each coordinate times a cutoff equal to one on $[e^j,e^{j+1}]$, rising linearly from zero at $e^j/2$ and falling linearly to zero at $2e^{j+1}$. Sum and use $H\dd u=tK\dd t$.

For a velocity put $f=x/t$, $p=f_u=v-f$. By Theorem B.1 and its proof, $p$ and $H^{1/2}f$ belong to $L^2$. On a unit interval $I$, the equation $p_u=-p-Hf$ gives
\[
 \sup_I|p|\le 2\|p\|_{L^2(I)}+C_n^{1/2}\|H^{1/2}f\|_{L^2(I)}
\]
by starting at a point of at most root mean square size. Thus $H^{1/2}p\in L^2$, including for unbounded spikes of $H$. Since $v_u=-Hf$, velocities are admissible.
\newpage
Their energies on $[\log a,\infty)$ are uniformly bounded for all sufficiently late launches of unit speed at $a$ (take $\log a$ integral). Indeed $|F|\le1$ and $\int_{-\infty}^\infty g\dd w\le1/2$ in the launch calculation of Theorem B.1. Thus $\|p\|_2$ is uniformly bounded by the formula there for $f_u$, and $|v|=|(I-A)F|\le1$. The integrated identity for $f^Tp+|f|^2/2$ bounds $\int f^THf$ uniformly as well. The unit interval estimate now applies.

Suppose an admissible class is orthogonal to every velocity. For a unit launch $v$ at $a$, integrating $(w^Tv)_u$ yields
\[
 |w(\log a)^T v(\log a)|\le
 E_{[\log a,\infty)}(w)^{1/2}E_{[\log a,\infty)}(v)^{1/2}.
\]
Choose the launch along $w(\log a)$ when nonzero and let $\log a$ tend to infinity through integers. The class vanishes. Since the velocity image is finite dimensional, it fills the quotient. The same argument works for the first order flow: $y_u=-Hy$ gives energy at most $|y(u_0)|^2$ on $[u_0,\infty)$ by differentiating $|y|^2$. Every late initial value extends backwards to the fixed starting time. This argument for first order flows needs only local integrability and positivity in the semidefinite sense.

For clarity, the purely discrete test uses
\[
 B_j=\int_j^{j+1}H\dd u=\int_{e^j}^{e^{j+1}}tK(t)\dd t .
\]
A sequence $w_j$ comes from an admissible path at the integers exactly when
\begin{equation}\label{B-disc}
 \sum_j\left(w_j^TB_j w_j+\Delta_j^T B_j^\dagger\Delta_j\right)<\infty,
 \quad \Delta_j=w_{j+1}-w_j\in\mathrm{ran}\,B_j ,
\end{equation}
where the dagger denotes the Moore--Penrose inverse. In fact the map $h\mapsto\int_j^{j+1}H^{1/2}h$ times its adjoint is $B_j$. The minimum cost control is $H^{1/2}B_j^\dagger\Delta_j$, by orthogonality to the kernel. For either direction use
$\sup_{[j,j+1]}|w-w_j|^2\le C_n\int_j^{j+1}|h|^2$
to exchange the two position costs up to a finite error in the $L^2$ norms. The oscillation on each unit interval tends to zero. Thus the discrete classes and all limits are unchanged under replacement by $\bar H$. Apply the first order argument again. This proves all assertions.
\end{proof}

\paragraph{A matrix product version.}
For any fixed integer $m$ sufficiently large, let $T_j=e^{-B_{j-1}}\cdots e^{-B_m}$ for $j>m$. Then
\[
 d=\mathrm{rank}\left(\lim_{j\to\infty}T_j^T T_j\right).
\]
The limit exists by contraction. Every velocity converges precisely when $T_j$ converges, by the common classes and the vanishing oscillation between integers. The order of factors is essential.
\clearpage
\section{A spectral series with overlapping intervals}
There is a simpler test if the integrated stiffness controls the directions transverse to a possible surviving subspace. For the first order flow we may change clock by any increasing locally absolutely continuous bijection of tails with locally absolutely continuous inverse, transforming $H\dd u$ as a matrix measure. Let $B_j$ now be its masses on successive unit intervals of the new clock, with $\sup_j\tr B_j<\infty$. Write $s_k(B)$ for the sum of the $k$ smallest eigenvalues.
\begin{theorem}[Overlapping intervals]\label{B-windows}
For $1\le k<n$, suppose $\lambda_{k+1}(B_j)\ge c>0$ eventually. Then $d\le k$ and
\[
 d=k\quad\Longleftrightarrow\quad
 \sum_j s_k(B_j+B_{j+1})<\infty .
\]
In particular, in the plane with $K>0$ and infinite first moment, divide time into successive intervals of unit mass for $t\tr K(t)\dd t$. Then $d=1$ exactly when the sum of the smaller eigenvalues of the consecutive double intervals is finite. Otherwise $d=0$.
\end{theorem}
\begin{proof}
Work with $y_u=-Hy$ in the new clock, renaming its variable $u$. For a solution, the squared oscillation on any double interval is bounded by its trace mass times $\int y^THy$ there. Thus
$\sum_j y(j)^T(B_j+B_{j+1})y(j)<\infty$ by bounded overlap. For $l$ independent limiting classes, choose them orthonormally and use the minimum trace argument of Theorem B.1 to get $\sum_j s_l(B_j+B_{j+1})<\infty$. This proves necessity and the upper bound.

Conversely put $e_j=s_k(B_j+B_{j+1})$. Let $P_j$ project on the lowest $k$ directions of $B_j$, uniquely defined eventually since $s_k(B_j)\le e_j\to0$. For an orthonormal bottom frame $U$ of the double interval, $\|(I-P_i)U\|_F^2\le e_j/c$ for $i=j,j+1$, where the subscript denotes Frobenius norm. Hence $\|P_j-P_{j+1}\|_F^2\le 8e_j/c$ by the projection distance identity. Choose orthonormal frames $W_j$ of $P_j$ successively by projecting $W_j$ onto $P_{j+1}$ and taking its polar factor. Since $W_j^TP_{j+1}W_j=I+O(e_j)$,
\[
 \|W_{j+1}-W_j\|=O(\sqrt{e_j}),\qquad
 \|W_j^T(W_{j+1}-W_j)\|=O(e_j).
\]
For any solution started at $m$ with $|y(m)|\le1$, put $a_j=\int_j^{j+1} y^THy$. Then $\sum_{j\ge m}a_j\le1/2$ and $|(I-P_j)y(j)|\le C\sqrt{a_j}$ by the same oscillation estimate on one interval and the gap. The equation gives
$|W_j^T(y(j+1)-y(j))|\le\sqrt{e_j a_j}$.
Consequently the change of $W_j^Ty(j)$ in one step is bounded by $C(e_j+\sqrt{e_j a_j})$, using also $|y(j+1)-y(j)|\le C\sqrt{a_j}$. The total change tends uniformly to zero as $m\to\infty$. Starting with $y(m)=W_m b$ shows that the limiting norm is at least $|b|/2$ for late $m$, by homogeneity. This gives $k$ independent classes. In the planar clock $\tr B_j=1$, so $\lambda_2(B_j)\ge1/2$.
\end{proof}

\paragraph{Where overlap matters.}
For the first order test take trace-one rank-one projectors constant on successive units and alternating between the two coordinate axes. Each single interval has zero smallest eigenvalue, but each double interval has smallest eigenvalue one. The product contracts both directions. The proof also gives $y(j)=W_j b_\infty+o(1)$ in the convergent-series case and every $b_\infty$ occurs. Thus convergence of the transported frames themselves tests convergence of all velocities in this case.
\clearpage
\section{Finite minimizations and a question about excitation}
The argument for the first order flow in Theorem~\ref{B-rank} is independent of the spring. Let $H\ge0$ be any locally integrable symmetric coefficient of $y_u=-Hy$. If $\int\tr H$ is finite the limiting rank is full, for instance by the determinant formula. Otherwise partition into successive finite intervals of unit trace mass. Flat portions may be assigned to either neighboring interval. The discrete proof uses only the mass bound and vanishing oscillation within each interval, so it applies without any hypothesis on the inverse clock. In particular it applies to a rank-one signal $H=\phi\phi^T$ with locally square integrable $\phi$.

\begin{corollary}\label{B-finite}
With unit trace masses $B_j$, let $z^T Q_{m,N}z$ be the minimum of \eqref{B-disc} over steps $m\le j<N$, starting with $w_m=z$ and with free $w_N$. The limit $Q_m=\lim_{N\to\infty} Q_{m,N}$ exists. If $d$ is the dimension of the first order quotient, the smallest $d$ eigenvalues of $Q_m$ tend to zero as $m\to\infty$ and all remaining eigenvalues are at least $1/2$ for every $m$. For the spring, the same conclusion holds with its velocity rank whenever these unit masses are taken for $H=t^2 K$ in logarithmic time.
\end{corollary}
\begin{proof}
The minima are quadratic by finite-dimensional least squares on the allowed increments. They increase with $N$ and are bounded by $2|z|^2$ by taking $w_{j+1}=(I-B_j)w_j$: the cost is $2w_j^TB_j w_j$ and the squared norm drops by at least $w_j^TB_j w_j$. The infinite minimum equals the limit by taking a diagonal subsequence of finite minimizers. Indeed $\|B_j\|\le1$ and
\[
 \big||w_{j+1}|^2-|w_j|^2\big|
 \le w_j^T B_j w_j+2\Delta_j^T B_j^\dagger\Delta_j
\]
by the range constraint and Cauchy--Schwarz. This gives compactness at each index. The minimizer is unique by strict convexity in allowed increments, and depends linearly on $z$ by the variational equations (orthogonality to all finite-cost variations of zero initial value).

The map from $z$ to the minimizing class has rank at most $d$. On its kernel the sequence tends to zero, so the displayed bound gives cost at least $|z|^2/2$. Conversely, take $d$ sequences orthonormal at infinity. Their tail costs tend uniformly to zero on the coefficient unit sphere and their values at $m$ become orthonormal. Min--max proves the assertion.
\end{proof}

Consequently convergence to zero for every solution is equivalent to the following condition on interval integrals alone: for every sufficiently late $m$ some finite $N>m$ has $Q_{m,N}\ge I/4$. The witnesses can depend on the starting interval. In the plane the proof of Theorem~\ref{B-windows} on the same mass partition gives the simpler divergent-series criterion, since its oscillation bound only uses interval masses. These tests address the fixed-signal stability issue in Remark R7 of Barabanov and Ortega. Stability itself follows from contraction. They do not assert uniform rates or robustness to arbitrary perturbations of a regressor. The criterion is asymptotic even though each minimization is finite.

\clearpage
\section{Checks and consequences}
\paragraph{Stability under changes of the coefficient.}
On any common partition into consecutive finite intervals with endpoints tending to infinity and uniformly bounded trace masses, suppose two sets of interval matrices obey
\[
 c B_j\le \widetilde B_j\le C B_j,\qquad 0<c\le C<\infty .
\]
The ranges agree, and on the common range the inverse inequalities hold with reciprocal constants. Thus the two tests \eqref{B-disc} admit exactly the same sequences. Oscillations within each interval vanish for either first order system, so they have the same classes as paths. This permits arbitrary rearrangement within a block preserving its mass. It applies to velocities when both springs meet the no-return hypothesis. In fact then the unit log-time mass bound is automatic, and one may use any common partition having the stated mass bound via the first order correspondence.

\paragraph{A separate check using the series.}
For all three laws take clock $L=\log u$, so $dL=q\dd u$ and the stiffness density is $H/q$. Its trace tends to one, giving the planar gap. For $K_1$ the integral of the first diagonal entries over all late intervals is finite. For $K_2$, test each double interval $[j,j+2]$ on $R(\log j)e_1$. The angular departure is $O(1/j)$ there and the three entries of $C/q$ are respectively $O(j^{-2}), O(j^{-1}), 1$. The double-interval cost is $O(j^{-2})$. For $K_3$ the angle derivative in this clock is $e^L/L^2$. Integrating the oscillatory projector by parts on each double interval with reciprocal derivative $L^2e^{-L}$ gives its integral as $I+O(j^2e^{-j})$. The density differs from that projector by $o(1)$ uniformly on the tail. Thus the three ranks are independently recovered as $1,1,0$.

\paragraph{Relation to earlier work.}
A common shift of time places the examples on $[0,\infty)$. The speed theorem addresses the undamped symmetric systems question on p.~340 of Krisner and Troy \cite{KT}. The square identity and Riccati comparison are classical disconjugacy techniques. See Kim \cite{Kim} and Part A.

The first order equation is a degenerate gradient flow. Compare Barabanov and Ortega \cite{BO}, especially their planar analysis, and Chitour, Mason and Prandi \cite[Theorem 1.5]{CMP} on generalized persistent excitation. The latter gives a sharp guarantee for a class with imposed interval bounds. The divergent-series implication for full decay in the planar test also follows by such excitation bounds on one parity of disjoint pairs. Here the finite-series converse uses the transverse gap and overlap for a given coefficient. The main structural assertion is the identity of asymptotic classes for the second order equation and the two first order flows.

\paragraph{Provenance and checks.}
ChatGPT generated the arguments and most of the text under the contributor's direction. The internal checks were AI-assisted. No human verification of the arguments or external refereeing is claimed.
Computational checks are available in \href{https://github.com/long-mathematics/aging-oscillators/blob/9c397e4f6275c950770813a3fcb7e80d2edb2331/check_matrix.py}{\texttt{check\_matrix.py}}, \href{https://github.com/long-mathematics/aging-oscillators/blob/9c397e4f6275c950770813a3fcb7e80d2edb2331/check_geometry.py}{\texttt{check\_geometry.py}}. They test specific claims and examples and do not establish the general theorems.
\begin{small}

\end{small}

\begin{thebibliography}{99}
\bibitem{KT} E. V. Krisner and W. C. Troy, \href{https://doi.org/10.3934/dcds.2025102}{New insights into the behavior of the classic aging spring problem}, Discrete Contin. Dyn. Syst. 46 (2026), 331--347.
\bibitem{base} C. D. Long, \href{https://hexagonmath.org/2612.07724v1}{Aging oscillators beyond exponential decay: A quantitative Bessel connection formula with a varying order}, Hexagon 2612.07724v1 (2026).
\bibitem{comp} C. D. Long, \href{https://hexagonmath.org/2612.07725v1}{Resonance statistics for aging oscillators: Smooth quantization, joint equidistribution and reversal windows}, Hexagon 2612.07725v1 (2026).
\bibitem{AKW} T. Aktosun, M. Klaus and R. Weder, \href{https://arxiv.org/abs/1105.1794}{Small-energy analysis for the selfadjoint matrix Schr\"odinger operator on the half line}, \href{https://doi.org/10.1063/1.3640029}{J. Math. Phys. 52 (2011), 102101}.
\bibitem{SU} H. Schulz-Baldes and L. Urban, \href{https://arxiv.org/abs/1907.11494}{Space versus energy oscillations of Pr\"ufer phases for matrix Sturm--Liouville and Jacobi operators}, \href{https://doi.org/10.58997/ejde.2020.76}{Electron. J. Differential Equations 2020, no. 76, 1--23}.
\bibitem{Weder} R. Weder, \href{https://arxiv.org/abs/1705.03157}{The number of eigenvalues of the matrix Schr\"odinger operator on the half line with general boundary conditions}, \href{https://doi.org/10.1063/1.5008655}{J. Math. Phys. 58 (2017), 102107}.
\bibitem{Kim} W. J. Kim, \href{https://doi.org/10.1137/0517078}{Disconjugacy and comparison theorems for second-order linear systems}, SIAM J. Math. Anal. 17 (1986), 1104--1112.
\bibitem{BO} N. Barabanov and R. Ortega.
\href{https://doi.org/10.1016/j.sysconle.2017.09.005}{On global asymptotic stability of $\dot x=-\phi(t)\phi^\top(t)x$ with $\phi$ not persistently exciting}.
\emph{Systems \& Control Letters} 109 (2017), 24--29.
\bibitem{CMP} Y. Chitour, P. Mason and D. Prandi.
\href{https://arxiv.org/abs/2006.02935}{Worst exponential decay rate for degenerate gradient flows subject to persistent excitation}.
arXiv:2006.02935v1. Published as P. Mason, Y. Chitour and D. Prandi, \emph{SIAM J. Control Optim.} (2021). \href{https://doi.org/10.1137/20M1343427}{doi:10.1137/20M1343427}.
\bibitem{SH} P. \v Sepitka and R. \v Simon Hilscher, \href{https://doi.org/10.1016/j.jde.2015.06.027}{Principal and antiprincipal solutions at infinity of linear Hamiltonian systems}, J. Differential Equations 259 (2015), 4651--4682.
\end{thebibliography}
\end{document}